\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}

\usepackage{microtype}
\usepackage[textwidth=6in,textheight=8.45in,centering]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{sea}{RGB}{12,74,92}
\usepackage[colorlinks=true,allcolors=sea,bookmarksnumbered=true]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\hypersetup{pdftitle={A sharp Hawaiian Whitehead theorem and compactified telescopes invisible to shrinking spheres},pdfauthor={David Ganz},pdfsubject={Homotopy theory and geometric topology},pdfkeywords={Hawaiian groups, mapping telescopes, Moore spaces, K-theory}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\widetilde K}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\id}{\mathrm{id}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{\color{sea}\bfseries A sharp Hawaiian Whitehead theorem and compactified telescopes invisible to shrinking spheres}
\author{David Ganz\\[-1pt]\small\href{https://orcid.org/0009-0007-5800-6981}{ORCID 0009-0007-5800-6981}}
\date{}
\begin{document}
\maketitle
\vspace{-1.3em}

\begin{abstract}
A based map between connected one-point compactifications of countable locally finite polyhedra of dimension at most $d$ is a based homotopy equivalence if it induces isomorphisms of the Hawaiian groups in degrees $1$ through $d$. This range is sharp. We also give the component conditions for disconnected compactifications. In unbounded dimension we construct weakly contractible Peano compactifications with trivial infinite-dimensional Hawaiian group at infinity. Their reduced complex $K$-groups in each parity can be prescribed as countably many copies of each cyclic group from any set of odd prime powers. Even at a single odd prime this gives continuum many homotopy types. Every nontrivial example has infinite homotopy dimension. The proofs use simultaneous relative fillings in finite dimension and bonding maps that annihilate all sphere classes while inducing split injections in $K$-theory.
\end{abstract}
{\small\linespread{1.02}\selectfont\tableofcontents}\clearpage

\section{Introduction}

The ordinary Whitehead theorem detects homotopy equivalences of connected CW complexes by homotopy groups \cite[Theorem 4.5]{AT}. At the point added to compactify an infinite polyhedron, a different issue arises. Even when individual sphere maps extend over disks, the extensions of a sequence of small spheres may have to leave a fixed neighborhood. Hawaiian groups record the extra control needed in the cellular argument below.

Throughout, a polyhedron has a countable locally finite triangulation. Write $L^+=L\cup\{o\}$ for its one-point compactification, based at $o$. We allow the empty polyhedron and add an isolated point if $L$ is compact. Maps and homotopies of pointed spaces preserve the distinguished point unless otherwise specified.

For $n\ge1$ let $\mathbb H_n$ be the shrinking wedge of countably many copies of $S^n$. A neighborhood of the common point contains all but finitely many whole summands and restricts to neighborhoods in the others. Write
\[
 \HH_n(X,o)=[\mathbb H_n,X]_*,
 \qquad
 \HH_\infty(X,o)=[\mathbb H_\infty,X]_*,
\]
where $\mathbb H_\infty$ is the shrinking wedge of the $\mathbb H_n$ over all positive $n$, as in Karimov and Repov\v{s} \cite{KR06,KR10}. Multiplication is the usual sphere multiplication on each summand. Every positive dimension occurs infinitely often in $\mathbb H_\infty$.

For Hawaiian groups of products, weak joins and cones see Babaee, Mashayekhy and Mirebrahimi \cite{BMM}. The map taking a Hawaiian class to its sequence of ordinary homotopy classes has an image described by convergence in the whisker topology \cite{BMMT}. In our argument it is essential to control the images of the homotopies themselves. The related problem of computing ordinary homotopy groups with a shrinking wedge as the target is studied in \cite{Brazas}.

A countable family \emph{shrinks} to $o$ if each neighborhood of $o$ contains the images of all but finitely many members. A map from either wedge is exactly a shrinking family of based sphere maps. A homotopy is exactly a shrinking family of based homotopies. Necessity for homotopies follows by compactness of the time interval at the common point. Conversely the finitely many exceptional spheres can be treated individually at every time. Thus equality in a Hawaiian group gives simultaneous control on the homotopies without any local contractibility assumption.

\begin{mainthm}\label{thm:A}
Let $X=L^+$ and $Y=M^+$ be connected, with $\dim L,\dim M\le d<\infty$. If $f:X\to Y$ induces isomorphisms on $\HH_n$ for $1\le n\le d$, then $f$ is a based homotopy equivalence. For each $d\ge1$ the degree $d$ test cannot be omitted.
\end{mainthm}

This answers Problem 5.2 of \cite{KR10} for connected compactifications. The formulation there also allows disconnected spaces. In that generality the answer is negative, and Proposition~\ref{prop:components} gives the exact extra conditions. The dimension bound comes from distinguishing an extension in the target subspace from a homotopy comparing two extensions. The last step only requires the former.

Karimov and Repov\v{s} \cite[Theorems 3.1 and 4.1]{KR10} constructed noncontractible weakly contractible Peano compactifications with all finite-dimensional Hawaiian groups trivial, and showed that the infinite-dimensional group detects the example associated with Taylor's sequence \cite{Taylor}. Their Problem 5.3 asks whether the single functor $\HH_\infty$ detects equivalences for compactifications of connected polyhedra without a dimension bound.

\begin{mainthm}\label{thm:B}
Let $S$ be any set of odd prime powers $p^e$ with $e\ge1$. There is a connected polyhedron $L_S$ such that $X_S=L_S^+$ is a weakly contractible Peano continuum and
\[
 \HH_n(X_S,o)=0\quad(n\ge1),\qquad \HH_\infty(X_S,o)=0 .
\]
For $s=0,1$ its reduced complex $K$-group is
\begin{equation}\label{eq:K}
 \KK^s(X_S)\ \cong\
 \bigoplus_{b\in S}(\Z/b)^{(\N)} ,
\end{equation}
where the parentheses denote a countable direct sum. If $S\ne\varnothing$, no finite-dimensional Hausdorff space homotopy dominates $X_S$. For $S=\varnothing$ one can take $L_S$ to be a ray.
\end{mainthm}

For nonempty $S$ the constant map to the compactified ray, with value its point at infinity, gives a negative answer to Problem 5.3. These examples have unbounded dimension and do not supply the finite-dimensional continuum asked for in Problem 5.1 of \cite{KR10}. The construction changes the bonding maps in the compactified telescope method. Passing from a product to a smash product kills every homotopy group at once. A stable splitting and the periodic maps of Adams \cite[Theorem 1.7]{Adams} retain the prescribed torsion.

\section{Small paths and simultaneous extensions}

A pointed space has the \emph{shrinking path property} if every point can be joined to the basepoint and a sequence of points converging to the basepoint can be joined to it by a shrinking sequence of paths.

\begin{lemma}\label{lem:paths}
A connected compactification $L^+$ has the shrinking path property.
\end{lemma}
\begin{proof}
There is no nonempty compact component of $L$, since such a component would be both open and closed in $L^+$. Given a compact subset of $L$, enclose it in a finite subcomplex $K$. Delete the vertices of $K$ from the one-skeleton, with their incident edges. Every finite component left in the graph must meet a former neighbor of a deleted vertex. Otherwise it was already a finite graph component, giving a compact polyhedron component. Thus only finitely many finite components remain. The closed stars of their vertices and of the deleted vertices form a finite subcomplex.

A point outside this larger subcomplex can move in its simplex to a vertex of an infinite remaining graph component. From there an infinite simple edge ray exists by local finiteness, by taking nested initial segments of arbitrarily long simple paths. Such a ray leaves every finite subcomplex and ends continuously at $o$ after reparametrization. The path avoids $K$. The same argument without deletions gives paths from every point. An increasing finite exhaustion gives the shrinking assertion.
\end{proof}

Form the reduced mapping cylinder
\[
 C=(X\times I\sqcup Y)/\big((x,1)\sim f(x),\
                         \{o_X\}\times I\sim o_Y\big)
\]
where $I=[0,1]$, and identify $X$ with the bottom of $C$. Both end spaces embed since the equivalence relation on the compact metrizable disjoint union is closed. The based deformation retraction onto $Y$ identifies the map on Hawaiian groups of $X\hookrightarrow C$ with that of $f$. The space $C$ has the shrinking path property by this deformation and Lemma~\ref{lem:paths} for $Y$. A based homotopy carries shrinking families to shrinking families uniformly in time.

\begin{lemma}[Simultaneous fillings]\label{lem:fill}
Suppose $X\subset C$ are pointed spaces with the shrinking path property. Consider a shrinking family of maps
\[
 a_j:(D^k,S^{k-1})\longrightarrow(C,X),\qquad k\ge1.
\]
For $k\ge2$ assume $\HH_{k-1}(X)\to\HH_{k-1}(C)$ is injective. Then there are shrinking disks $b_j:D^k\to X$ with the same boundaries. If in addition $\HH_k(X)\to\HH_k(C)$ is surjective, the disks can be chosen with shrinking homotopies $a_j\simeq b_j$ in $C$ relative to the boundary. In degree zero a shrinking family of points can be moved into $X$ by shrinking paths.
\end{lemma}

\begin{proof}
Finite families are included by padding with constants. To change basepoints, represent a marked sphere as $I^n/\partial I^n$. Place the map on a smaller concentric cube and run a path between the two basepoints across the intervening collar. Transport followed by reverse transport cancels by contracting a path followed by its reverse. These operations and their homotopies use only the given images and the paths. They transport products to products, including conjugation for loops. A disk filling yields a based null homotopy by contracting the disk to the marked boundary point.

For $k\ge2$, join the marked boundary values to the basepoint by shrinking paths in $X$. Transport the boundaries along them. The disks $a_j$ show that the resulting shrinking family represents the identity in $\HH_{k-1}(C)$. Injectivity supplies shrinking based null homotopies in $X$. Reverse the transports and cone to get the required $b_j$. For $k=1$ join the two endpoints by paths through the basepoint in $X$. The point assertion follows by paths in $C$.

For the comparison assertion, on $\partial(D^k\times I)$ use $a_j$ below, $b_j$ above, and the boundary values constant in time on the sides. Precompose the top map with a self-map of the disk fixed on its boundary, collapsing a smaller interior disk to its center. This change is homotopic to the identity relative to the boundary. Mark a point of the rim of the collapsed disk. Its value lies in $X$. Transport these marked $k$-spheres to the common basepoint along shrinking paths in $X$.

Surjectivity realizes the inverse family by shrinking $k$-spheres in $X$, with shrinking based comparison homotopies in $C$. Transport back and insert these spheres in the flattened disks, using the quotient by each rim. Pinching that rim gives the product of the old sphere class and the inserted class, with orientations chosen accordingly. For $k=1$ start at the marked endpoint of the inserted interval and read the two loops in traversal order. The comparison homotopies, path cancellations and contraction of a sphere product with its inverse give shrinking null homotopies of the modified boundary maps. Indeed the pinch and product models are related by fixed reparametrizations up to based homotopy, and the inverse product contracts by reversing the first cube coordinate. None of these operations adds images outside the given families and transports. Coning the null homotopies fills the cylinders. Their modified top faces give the claimed disks and their sides are unchanged.
\end{proof}

\section{The last dimension and the components}

\begin{lemma}\label{lem:prisms}
Let $Z=N^+$ for a polyhedron of dimension at most $d$, and let $A$ be a closed subpolyhedron together with the point at infinity. Under the assumptions of Theorem~\ref{thm:A}, a map $Z\to C$ carrying $A$ into $X$ can be deformed into $X$ relative to $A$. If $\dim N\le d+1$, the restriction to $A$ still extends to a map $Z\to X$.
\end{lemma}
\begin{proof}
Triangulate locally finitely respecting the subpolyhedron. Prescribe constant tracks on $A$ and move the other vertices using Lemma~\ref{lem:fill}. At each dimension $k\le d$ the original map on the bottom of the prism over a $k$-simplex, together with the assigned tracks on its sides, gives a $k$-disk with boundary in $X$. Use the comparison assertion of Lemma~\ref{lem:fill} on all these disks simultaneously. This supplies the top map in $X$ and a map on the whole prism. Indeed a relative disk homotopy gives a filling of the ball bounded by the two disks, by collapsing the constant side tracks.

The images of these prisms shrink over distinct simplices in each dimension. The bottom images do so by continuity at infinity, and each lower face belongs to finitely many simplices. This proves the assertion by induction using the shrinking conclusion of the lemma. Local finiteness gives continuity off infinity. There are only finitely many dimensions, so all tracks are continuous at infinity as well.

If cells of dimension $d+1$ remain, their bottom and side maps again form disks with boundary in $X$. Only the top maps are needed. Use the first assertion of Lemma~\ref{lem:fill} and discard the comparison requirement. This is where the degree $d$ injection suffices, with the path assertion for $d=0$. The resulting maps on top faces and the previous skeleton give the extension, continuous by the same shrinking argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Apply Lemma~\ref{lem:prisms} to the inclusion $Y\hookrightarrow C$ relative to its basepoint, obtaining $g:Y\to X$. Retraction to $Y$ gives $fg\simeq\id_Y$. In $C$ there is a based homotopy between $gf$ and $\id_X$ by the cylinder homotopy and the deformation just constructed. Regard this as a map on $(L\times I)^+$, which is $X\times I$ with the basepoint interval collapsed. Apply the extension assertion relative to the two ends and infinity. The resulting map into $X$ is a based homotopy $gf\simeq\id_X$.

For sharpness attach a single $S^d$ at the initial vertex of a ray and collapse that sphere. The compactification has a tail interval at infinity and is homotopy equivalent to $S^d$. For $1\le k<d$ every shrinking family of $k$-spheres contracts simultaneously. All but finitely many members lie in the tail interval and contract there by a linear contraction toward infinity, while the others contract by $\pi_k(S^d)=0$. The compactified ray is based contractible. The collapse fails to be an equivalence by degree $d$ homology.
\end{proof}

\begin{prop}\label{prop:components}
Drop connectedness in Theorem~\ref{thm:A}, retaining the Hawaiian hypotheses. The map is a based homotopy equivalence exactly when it induces a bijection of components and restricts to a homotopy equivalence on each component away from infinity.
\end{prop}
\begin{proof}
The component of infinity is the compactification of the union of noncompact components, or a singleton. This follows from the ray argument of Lemma~\ref{lem:paths}. Each other component is compact and open. The positive-dimensional Hawaiian groups at infinity only use its component, so Theorem~\ref{thm:A} applies there. Under the stated conditions, inverses and homotopies on all components assemble continuously. Each neighborhood of infinity contains all but finitely many whole compact components by local finiteness, and the component correspondence is bijective. Necessity follows by restricting homotopies to components.
\end{proof}

For example, add a disjoint circle to a ray and collapse the circle to a disjoint point. The compactified map induces isomorphisms on all positive Hawaiian groups at infinity. Even the based Hawaiian set in degree zero is preserved. A sequence converging to infinity has only finitely many terms outside the compactified ray, and in the extra component those terms can be joined independently by paths. The map fails to be a homotopy equivalence on the circle.

\section{Bonding maps with split injections in \texorpdfstring{$K$}{K}-theory}

For $b=p^e$ with $p$ odd let $M_r(b)=S^r\cup_b e^{r+1}$ be the cofiber of degree $b$ on the sphere, based at its vertex. Use polyhedral models for these spaces, using the mapping cone of a simplicial degree $b$ map on $S^r$ obtained by suspending a degree $b$ map of a circle. We use the cofiber sequence and Bott periodicity for reduced complex $K$-theory in the two parities \cite[Chapter 2]{VB}. Thus $\KK^*(M_r(b))$ is cyclic of order $b$ in degree $r+1$ modulo two and zero in the other parity.

Put $q(b)=2(p-1)p^{e-1}$. By Adams \cite[Theorem 1.7, proved in \S12]{Adams}, for all sufficiently large $r$ there is a based map
\begin{equation}\label{eq:Adams}
 M_{r+q(b)}(b)\longrightarrow M_r(b)
\end{equation}
inducing an isomorphism on both reduced $K$-groups. Adams gives this on the nonzero group for a suitable odd bottom dimension. The other group vanishes, and suspending gives all larger dimensions. We can choose a based representative by moving the image of the vertex by the homotopy extension property.

\begin{lemma}\label{lem:smash}
In stable homotopy, if $b,c$ are powers of distinct odd primes, $M_r(b)\wedge M_s(c)$ is zero. If $b,c$ are powers of the same odd prime and $b\mid c$, then
\[
 M_r(b)\wedge M_s(c)\ \simeq_{\rm st}\
 M_{r+s}(b)\vee M_{r+s+1}(b),
\]
with first inclusion given by the bottom sphere of the second factor.
\end{lemma}
\begin{proof}
Write $M(b)$ for the stable cofiber of multiplication by $b$ on the sphere spectrum. Stable cofiber exactness and the first stable stem $\pi_1^s=\Z/2$ give $\pi_0 M(b)=\Z/b$ and $\pi_1 M(b)=0$, since $b$ is odd. One can work with stable maps of finite complexes as the direct limit of maps of their suspensions \cite[Chapter 4]{AT}. Applying stable maps into $M(b)$ to the cofiber sequence gives $[M(b),M(b)]\cong\Z/b$ additively. Hence $b$ times its identity is zero. The smash in question is, up to shift, the cofiber of $c$ on $M(b)$. This map is invertible by B\'ezout when $b,c$ are coprime and null when $b\mid c$. The cofiber of the zero map splits with the stated inclusion.
\end{proof}

For fixed $b$ and sufficiently large $r$ the stable retraction in the equal-order case gives an actual based retraction up to homotopy
\[
 M_r(b)\wedge M_r(b)\longrightarrow M_{2r}(b).
\]
Indeed start with the two bottom dimensions equal and suspend the diagram far enough to realize both the map and its identity composite up to homotopy. Increasing both dimensions by one suspends the diagram twice under the standard smash identifications.

Choose a sufficiently large multiple $a$ of $q(b)$ and put $r=a+q(b)$. Use the map
\begin{equation}\label{eq:pair}
 M_r(b)\times M_r(b)\longrightarrow M_r(b)\wedge M_r(b)
 \longrightarrow M_{2r}(b)\longrightarrow M_a(b).
\end{equation}
The arrows are the quotient, the retraction just obtained and an iterate of \eqref{eq:Adams}, since $2r-a=a+2q(b)$.

\begin{lemma}\label{lem:bond}
Map \eqref{eq:pair} induces zero on all positive homotopy groups and a split injection by pullback on both reduced $K$-groups. The latter assertion persists after smashing the map with any finite based CW complex. Finite products of such maps also give split injections in reduced $K$-theory.
\end{lemma}
\begin{proof}
Both factor inclusions are killed by the quotient. Together they generate each positive homotopy group of the product. For $K$-theory the last arrow stays an isomorphism after smashing with a finite complex, by induction over its cells using the cofiber sequence and exactness in both parities. The middle arrow has a homotopy section. The first arrow has a stable section by the natural stable decomposition
\[
 A\times B\simeq_{\rm st} A\vee B\vee(A\wedge B).
\]
Indeed the inclusion of the wedge admits a retraction after suspension by pinching and using the projections, so its cofiber splits off stably. These splittings persist after further smash products. To treat a product map, replace one factor at a time. In the displayed decomposition the three induced maps are the given factor map, an identity and the smash with an identity. Each has split injective pullback.
\end{proof}

Enumerate all odd prime powers without repetition as $b_1,b_2,\ldots$. Put $q_j=q(b_j)$ and choose $a_j>j+2$ a multiple of $q_j$ large enough for all the constructions above at $a_j$ and higher multiples. Start with $P_0$ a point and for $i\ge1$ set
\[
 P_i=\prod_{\substack{j\le i\\ b_j\in S}}
        M_{a_j+(i-j)q_j}(b_j)^{\,2^{i-j}} .
\]
An empty product is a point. Define $f_i:P_{i+1}\to P_i$ by applying \eqref{eq:pair} to successive pairs of each old type, ignoring any newly introduced type. By Lemma~\ref{lem:bond} and the section of a projection,
\begin{equation}\label{eq:key}
 (f_i)_*=0\text{ on all }\pi_k,\ k\ge1,\qquad
 f_i^*:\KK^*(P_i)\longrightarrow\KK^*(P_{i+1})
 \text{ is split injective}.
\end{equation}
The product CW structures have one vertex and no positive cells in dimensions $\le i+1$. In particular $P_i$ is $(i+1)$-connected.

In each parity $\KK^*(P_i)$ is a finite direct sum of cyclic groups of orders among the selected $b_j$ at that stage. Split the product stably into a wedge of smashes over all nonempty subsets of the factors. Iterating Lemma~\ref{lem:smash} leaves only suspensions of Moore spaces of one of the selected orders. Moreover, for each fixed selected $b_j$ the multiplicities of $\Z/b_j$ in \emph{both} parities go to infinity. Each two-element subset of its $2^{i-j}$ copies gives one summand of that order in each parity.

\section{The compactified telescope}

Choose based simplicial representatives of the maps $f_i$ by simplicial approximation, subdividing each successive source relative to the chosen vertex with the target already triangulated. Homotopy preserves \eqref{eq:key}. Place $P_i$ at height $i$ and attach the mapping cylinder from $P_{i+1}$ down to $P_i$ between levels $i+1$ and $i$. Denote the union by $L_S$, its compactification by $X$, and the closed tail from height $i$ together with infinity by $T_i$.

We justify the polyhedron assertion for these cylinders. For a simplicial map with source barycentric coordinates $x_i$ and target coordinates $y_j=\sum_{i\mapsto j}x_i$, let $t$ run from zero to $\max_j y_j$, rescaling the interval continuously over the source. In the join of target and source take respective weights
\[
 B_j=(y_j-t)_+,\qquad
 A_i=x_i\min(1,t/y_j)\quad(i\mapsto j)
\]
with zero value for $y_j=0$. Include the entire target at the bottom. The formulas are continuous since $A_i\le x_i$. For positive $t$ one recovers $t=\max_j\sum_{i\mapsto j}A_i$, then $y_j=B_j+\sum_{i\mapsto j}A_i$ and finally $x_i$ by proportion in each positive group. At zero the identification is exactly by the given map. The image is polyhedral. Choose a source simplex supporting the $A_i$, require the $B_j$ supported on its image, and impose $\sum_{i\mapsto j}A_i=t$ whenever $B_j>0$. Together with the maximum formula these are finite unions of linear conditions, using the alternatives $B_j=0$ or equality. Adding the target gives a finite union of polytopes with both ends subpolyhedra. Compactness gives the homeomorphism with the topological cylinder. Common subdivisions on shared ends extend over the cylinders, giving a countable locally finite triangulation.

Every $T_i$ is a neighborhood of infinity and the tails shrink to it. The ray of basepoints shows that tails, including the open tails obtained by omitting a bottom level, are path connected. Thus $X$ is a compact connected metrizable space locally connected at infinity as well as off it, a Peano continuum.

\begin{lemma}\label{lem:tails}
The inclusion $P_i\to T_i$ is a weak homotopy equivalence. With basepoints transported along the ray, the map on homotopy groups of $T_{i+1}\hookrightarrow T_i$ corresponds to $(f_i)_*$.
\end{lemma}
\begin{proof}
First $T_m$ is $k$-connected for $m>k\ge1$. Build $T_m$ from $T_{m+1}$ by adjoining the basepoint interval to the lower vertex, then the positive cells of $P_m$, then the open prisms over positive cells of $P_{m+1}$ in increasing source dimension. The bottoms use $f_m$. These finite attachments use the small CW structures independently of the triangulations. After the initial interval, which retracts onto its upper endpoint, every attached cell has dimension greater than $k+1$.

Here is a direct reason that such attachments let us push a sphere of dimension at most $k$ into the preceding space, fixing its basepoint there. In the interior of the last attached cell use coordinates on an open ball. On the inverse image of a smaller closed ball approximate the coordinate map by a piecewise linear map of the sphere into Euclidean space, extending the coordinates first by a cutoff. Interpolate with the original map in an intermediate annulus, taking the approximation close enough that this annulus misses a still smaller central ball. The piecewise linear image has lower dimension and misses a point of this central ball. Radial retraction away from that point pushes the map into the preceding space, fixed outside the cell. Repeating in reverse attachment order proves the pushing property without a CW assumption on the infinite tail.

Apply this to a sphere based at infinity in $T_m$, then repeat in $T_{m+1}$ and successive tails in time intervals accumulating at one. The homotopy extends by the constant map at time one since the tails shrink. This proves the connectivity assertion.

For fixed $i$ and $k\ge2$ take $m>\max(i,k+1)$. The finite telescope from $i$ to $m$ deformation retracts to $P_i$. Its intersection with $T_m$ is $P_m$. Replace this decomposition by an open cover by splitting in the product collar just below $P_m$. Its two members and intersection have the homotopy types of the indicated pieces by sliding along the collar. By van Kampen $T_i$ is simply connected. Both $P_m$ and $T_m$ are $(k+1)$-connected, so Mayer--Vietoris gives an isomorphism from the finite telescope on integral homology through degree $k+1$. The relative Hurewicz theorem, applied successively starting with the simply connected pair, gives zero relative homotopy groups through $k+1$ and the desired isomorphism through $k$ \cite[\S4.2]{AT}. Finally the cylinder homotopy identifies the tail inclusion with $f_i$ on homotopy groups as asserted.
\end{proof}

Since $P_0$ is a point, $X=T_0$ is weakly contractible. By Lemma~\ref{lem:tails} and \eqref{eq:key}, enlarging a tail by one level kills every positive sphere dimension simultaneously. Given a shrinking sequence of based spheres at infinity of arbitrary positive dimensions, all but finitely many lie in tails $T_{i_j+1}$ with $i_j\to\infty$. Null homotope each of these within $T_{i_j}$ and the exceptional ones within $X$. The resulting based null homotopies shrink. This proves the Hawaiian assertions, in particular the one for $\HH_\infty$.

\section{The two reduced groups and homotopy dimension}

Let $A_m$ be the finite telescope from height zero through $m$. This is contractible, and the quotient
\[
 Q_m=X/T_m=A_m/P_m
\]
is a finite CW complex, with the structure induced by the triangulated pair. The further collapses $Q_{m+1}\to Q_m$ give an inverse system with limit $X$. Indeed the quotient maps separate points, and every compatible sequence has a preimage by compactness applied to the nested fibers. Exactness for the finite pair gives
\[
 \KK^{s+1}(Q_m)\cong\KK^s(P_m).
\]
Retracting the last cylinder of $A_{m+1}$ to its bottom maps $P_{m+1}$ by $f_m$ and induces precisely the further collapse on quotients. Hence naturality identifies the pullbacks with $f_m^*$.

For completeness, continuity here gives
\begin{equation}\label{eq:limit}
 \KK^{s+1}(X)\cong\varinjlim_m\KK^s(P_m).
\end{equation}
To see the continuity assertion for degree zero, classify complex bundles on compact spaces by maps to finite complex Grassmannians, allowing stabilization \cite[Chapter 1]{VB}. A continuous map from $X$ to such a Grassmannian can be uniformly approximated, in a Euclidean embedding, by a map factoring through a stage. Indeed the union of the real coordinate algebras pulled back from the stages contains constants and separates points. Apply Stone--Weierstrass to each coordinate, then a neighborhood retraction onto the Grassmannian. Sufficiently close maps are homotopic by retracting straight segments. The same argument for $X\times I$, using $Q_m\times I$, descends homotopies up to small endpoint errors, which can be corrected by short homotopies on the stage since $X\to Q_m$ is onto. This proves descent of bundles and of stable identifications. Taking reduced groups commutes with this passage by the splitting at the basepoint. For the other degree apply the same argument to the reduced suspensions. The suspension of this limit is the limit of the suspended quotients, again by separation and compactness. This proves \eqref{eq:limit}.

Since the finite-stage inclusions split by \eqref{eq:key}, the direct limit is the direct sum of the initial group and successive complements. By uniqueness of elementary divisors of finite abelian groups the complements contain only cyclic orders from $S$. The multiplicities of every selected order tend to infinity in each parity. This proves \eqref{eq:K}. In particular the set $S$ can be read from either group $G=\KK^s(X)$. With $D[p]$ denoting the subgroup of $D$ killed by $p$,
\[
 p^e\in S\quad\Longleftrightarrow\quad
 \frac{(p^{e-1}G)[p]}{(p^eG)[p]}\ne0 .
\]
On a cyclic summand of order $p^j$ this quotient is nonzero exactly for $j=e$, and the construction commutes with direct sums. Varying $S$ even among the powers of a single odd prime gives continuum many distinct homotopy types.

\begin{prop}\label{prop:dom}
Every map $B\to X$ from a finite-dimensional compact Hausdorff space kills both reduced complex $K$-groups by pullback.
\end{prop}
\begin{proof}
Since $P_m\subset A_m$ is a cofibration and $A_m$ is contractible, $Q_m$ has the homotopy type of the suspension of $P_m$. Use the unreduced suspension as a finite polyhedral model. Its connectivity tends to infinity. If $\dim B\le l$, every map from $B$ into an $l$-connected finite polyhedron is null homotopic. To see this, embed the target in Euclidean space and take a neighborhood retraction. Choose a finite open cover of $B$ on which the map has sufficiently small oscillation, then a finite open refinement of order at most $l+1$. A subordinate partition of unity gives a map into the nerve. Choose one image point per member, interpolate linearly on the nerve and retract to the target. The small oscillation ensures that each simplex and the straight homotopy from the original map before retraction stay in the retraction neighborhood. The new map factors through a complex of dimension at most $l$, proving the claim by connectivity.

By \eqref{eq:limit} represent any class on a stage as late as needed. Its pullback vanishes by the preceding null homotopy. For an unbased map this statement can be read in ordinary $K$-theory on classes vanishing at a point of the connected target.
\end{proof}

If $X$ is dominated by a finite-dimensional Hausdorff space, its identity factors up to homotopy through the compact image $B$ of the map from $X$ into that space. The image is closed and still finite-dimensional. Indeed extend a finite relative open cover and add the open complement before refining. Proposition~\ref{prop:dom} contradicts \eqref{eq:K} for nonempty $S$. For empty $S$ every stage is a point and the telescope is a ray. This completes the proof of Theorem~\ref{thm:B}.

\begin{cor}
For every group admitting a finite-dimensional aspherical Peano continuum as a realization, there is also an aspherical Peano realization of infinite homotopy dimension. Projection to the original realization induces isomorphisms of every homotopy and Hawaiian group at the chosen points.
\end{cor}
\begin{proof}
Take the product of the given continuum with any $X_S$ for $S\ne\varnothing$, using $o$ in the second coordinate. The product is a Peano continuum. Maps and homotopies into a product are coordinatewise, so the assertions on groups follow from Theorem~\ref{thm:B}. The second factor is a retract, precluding homotopy domination by a finite-dimensional Hausdorff space.
\end{proof}

Conner and Kent \cite[Conjecture 1]{CK} ask for equality between the least covering dimension of an aspherical Peano realization of a group and the homotopy dimension of each such realization. Here asphericity means vanishing of the higher homotopy groups, and homotopy dimension minimizes covering dimension over Hausdorff spaces in the homotopy type. The corollary gives a failure for every group in its scope. For the trivial group a failure already follows from the weakly contractible noncontractible Peano continua of \cite{KR10}, since a path-connected zero-dimensional Hausdorff space is a point. The distinction here is infinite homotopy dimension together with vanishing of the infinite-dimensional Hawaiian group.

\end{document}